\documentclass[11pt,a4paper]{article}
\usepackage[margin=25.4mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\else
\usepackage{fontspec}
\fi
\usepackage[hidelinks,bookmarks=false]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}

\newcommand{\disc}{\operatorname{disc}}

\newcommand{\tr}{^{\mathsf t}}
\author{Pengcheng Chen}
\date{30 December 2026}

\newcommand{\pos}[1]{(#1)_+}
\newcommand{\de}{\deg_S}
\title{Sharp Laurent depths for primitive minima\\
in each degree and at half size}
\begin{document}
\maketitle
\begin{abstract}
After polynomial substitution we minimize the degree of a binary
form on primitive polynomial pairs outside the original ring.
For indexed root prefixes and an upper bound $C_0$ on contact,
the sharp depths for the value, the winning labels and the minimizing
pairs are $(C_0-1)_+,C_0,(2C_0-1)_+$ in each degree $d\ge3$.
If the degree is even and an attainable half exists, they are
$(C_0-2)_+,(C_0-1)_+,(C_0-1)_+$. The value then follows from
a maximum-weight perfect matching. We also give sharp depths for
recognizing this case. The proofs use polynomial bases, Hankel
systems and explicit irreducible examples.
\end{abstract}

\section{Input and statement}
Put $R=\C[S]$, $B=\C[T]$ and embed $R$ by $S=P(T)$ with
$m=\deg P\ge2$. Write $F_P$ for substitution of $P$ into the coefficients of $F$.
Let $F\in R[X,Y]$ be homogeneous of degree $d\ge3$,
monic in $X$, irreducible over $\C(S)$, with distinct Laurent roots
$\beta_i\in\C((S^{-1}))$ of $F(z,1)$. Use highest Laurent degree,
$\deg 0=-\infty$, and $\pos{x}=\max(x,0)$. Write
\[
 \Delta_{ip}=\de(\beta_i-\beta_p),\quad
 c_p=\max\bigl(\{0\}\cup\{-\Delta_{ip}:i\ne p\}\bigr),\quad
 C=\max_p c_p .
\]
For every $p$ some $\Delta_{ip}>0$. Otherwise all roots differ
from their mean, a polynomial, by series of degree at most zero.
After translation all coefficients would be constant, contrary
to irreducibility.

For $v=(X,Y)\tr\in B^2$ require $\gcd(X,Y)=1$ and $v\notin R^2$.
These conditions imply $Y\ne0$. Write $t=\deg_TY$,
$U_i=\deg_T(X-\beta_i(P)Y)$ and $I(v)=\{i:U_i=\min_j U_j\}$.
The minimum is $N_F(P)=\min_v\deg_T F_P(v)$.
A winning label is a pair $(p,t)$ with $p\in I(v)$ for some
minimizer of that denominator degree. A family consists of
all minimizers with the same $(t,I(v))$.

Depth $L\in\mathbb Z_{\ge0}$ includes all coefficients down to
$S^{-L}$, including the full polynomial part. No coefficients of $F$
are supplied. The label output consists jointly of all winning
$(p,t)$, their nearest sets and the count of distinct families.
The pair output is the full set of ordered pairs, given by polynomial
parametrizations. In the tables a starred entry, when zero, means
that no root coefficients are needed. An unstarred zero requires
polynomial parts in the worst case. The word \emph{none} also means
no root coefficients.
Write $\Delta_{pp}=-\infty$. An \emph{attainable half}, for $d=2r$,
means that some admissible $v$ has $U_i=1-t$ at exactly $r$ roots
and $U_i>1-t$ elsewhere. We will see that this is equivalent to the
existence of a minimizing family with $r$ nearest roots. We do not
assume that merely seeing a cluster of size $r$ gives attainability.

\begin{theorem}\label{depth}
Suppose that $P$ and an integer $C_0\ge C$ are given. The sharp
uniform depths for indexed prefixes, with or without the full
difference matrix, are as follows.
\begin{center}
\begin{tabular}{lcc}
Output & Bound $C_0$ alone & Also given $\Delta$\\ \hline
$N_F(P)$ & $\pos{C_0-1}$ & $\pos{C_0-1}^{*}$\\
Labels, nearest sets and family count & $C_0$ & $C_0^{*}$\\
Minimizing ordered pairs & $\pos{2C_0-1}$ & $\pos{2C_0-1}$
\end{tabular}
\end{center}
For each fixed $d\ge3$ and each fixed $P$, all positive depths
are necessary even with $C=C_0$ and the full matrix $\Delta$ given.
\end{theorem}

\begin{theorem}\label{half}
Let $d=2r\ge4$ and promise an attainable half, without identifying it.
With the same input convention, the sharp depths for each fixed
$d,P$ are as follows.
\begin{center}
\begin{tabular}{lcc}
Output & Bound $C_0$ alone & Also given $\Delta$\\ \hline
$N_F(P)$ & $\pos{C_0-2}$ & none\\
Labels, nearest sets and family count
 & $\pos{C_0-1}$ & $\pos{2\lfloor C_0/2\rfloor-1}^{*}$\\
Minimizing ordered pairs
 & $\pos{C_0-1}$ & $\pos{C_0-1}$
\end{tabular}
\end{center}
All positive depths in this table remain sharp if $C=C_0$.
Without the promise, the sharp depths for deciding whether an
attainable half exists are those in the label row. This holds
whether $C_0$ is an upper bound or the exact value of $C$ is given.
The shorter value test assumes the promise.
\end{theorem}

The prefixes contain all nonnegative powers. If a pair is still
indistinguishable at depth $C_0-1$ with $C_0>0$, its difference
degree must be $-C_0$. Thus depth $\pos{C_0-1}$ knows all $\Delta_{ip}$.
Without a supplied bound, $C$ is the first nonnegative depth at
which all prefixes are distinct. One can read to this depth first.
If $H=\de F$ is known, a coarse bound is $(d-1)H$. Indeed
$H=\sum_i\pos{\de\beta_i}$ by multiplication of leading forms, and
\[
 C\le\sum_{i<p}\pos{-\Delta_{ip}}
 \le (d-1)H-\tfrac12\de\disc_z F(z,1).
\]
This follows by summing the positive difference degrees and using
the discriminant product. The last term may be omitted.

\paragraph{Related techniques.}
For continued fractions in function-field Thue inequalities see
Fuchs and Jadrijevi\'c~\cite[Section~3]{FJ}. For continued fractions
that accommodate vanishing Hankel determinants see Han~\cite{Han}.
Below we prove the column and precision statements directly.

\section{Normal degrees without inverting approximate series}
Fix $\beta=\beta_p$ and put $\gamma_k=[S^{-k}]\beta$ for $k\ge1$.
Call $b\ge0$ normal if
\[
 M_b=(\gamma_{i+j+1})_{0\le i,j<b},\qquad \det M_b\ne0
 \quad(\det M_0=1).
\]
For a polynomial column $Z=(a,q)\tr$ let $e(Z)=a-\beta q$.
At a normal degree $b$ solve for a monic $q$ of degree $b$ killing
the first $b$ negative coefficients of $\beta q$ and set
$U=([\beta q]_+,q)\tr$, where $[\,]_+$ keeps nonnegative powers.
The coefficient matrix is $M_b$. Write
$-r=\de e(U)$, so $r>b$ is finite by irrationality. If $b>0$, choose
$q'$ of degree below $b$ so the first $b$ negative coefficients of
$\beta q'$ are $(0,\ldots,0,1)\tr$. Set $V=([\beta q']_+,q')\tr$.
For $b=0$ take $q'=0$ and $V=(1,0)\tr$.

\begin{lemma}\label{normal}
The columns $U,V$ are unimodular and $r$ is the next normal degree.
For $b>0$, the test can be made at depth $2b-1$, the full columns
at $2b$, and $(U\bmod\C V,V)$ at $2b-1$. At $b=0$ use polynomial parts.
\end{lemma}
\begin{proof}
The determinant $e(U)q'-e(V)q$ is a polynomial of degree zero,
as $\de e(V)=-b$. For $b<n<r$, $q$ is a nonzero kernel vector
of $M_n$ after padding with zeros. A nonzero kernel vector $s$
of $M_r$ would give $Z=([\beta s]_+,s)\tr$ with
$\de e(Z)<-r$ and $\de s<r$. Then $\de\det(U,Z)<0$, so $Z$
is a nonzero polynomial multiple of $U$ by unimodularity.
Its residual cannot have smaller degree than $e(U)$.
This proves the assertion about $r$ and yields an unbounded
sequence of normal degrees starting at zero.

For $b>0$ the last entry of $M_b$ uses $\gamma_{2b-1}$ and the right
side for the monic $q$ uses $\gamma_{2b}$. Omit the last equation
for $q$. The remaining rows of $M_b$ are independent and their
kernel is spanned by $q'$. The polynomial parts change by the same
scalar multiple, proving the final assertion.
\end{proof}

These are also the continued fraction denominator degrees.
Start with $([\beta]_+,1)\tr$. For consecutive convergents
$p_{j-1}/q_{j-1},p_j/q_j$ and the next complete quotient $\alpha$,
\[
 \beta=\frac{p_j\alpha+p_{j-1}}{q_j\alpha+q_{j-1}},\qquad
 \de(p_j-\beta q_j)=-\de q_{j+1}
\]
by unimodularity and $\de\alpha>0$. Thus if $U$ represents the
convergent at $b$, the next denominator degree is $r$. The next
convergent, with monic denominator, solves the unique system at $r$.
This identification is optional below.

\section{The two choices at each normal degree}
Here $r$ again denotes a successor degree. We first give a local
bound which does not use normal degrees. Expand the pair uniquely as
\[
 v=\sum_{j=0}^{m-1}T^jv_j(P),\qquad v_j=(a_j,q_j)\tr\in R^2.
\]
Indeed the polynomials $T^jP^n$ for $0\le j<m$, $n\ge0$ have
distinct degrees and cover all nonnegative degrees. At least two
coefficient columns are independent over $\C(S)$. Otherwise all are
polynomial multiples of one primitive column over $R$ by B\'ezout,
and primitivity over $B$ would make $v$ a constant multiple of an
old column. Distinct residue classes of the leading degrees give
\[
 U_p=\max_j\{j+m\de(a_j-\beta_pq_j)\},\qquad
 t=\max_j\{j+m\de q_j\}.
\]
Taking a determinant using the residuals in the first row shows that
for every nonzero minor with $i<j$,
\[
 U_p+t\ \ge\ i+j+m\de\det(v_i,v_j)\ \ge\ 1.
\]
This also excludes zero residuals. At equality only the minor
$(0,1)$ can be nonzero and it is a unit. In particular all columns
with $j\ge2$ vanish.

For a branch $p$, choose the consecutive normal degrees $b,r$
with $mb\le t<mr$. Write $v=A U(P)+D V(P)$.
Both coefficients in $B$ are nonzero since a single column
would give an old pair by primitivity. The determinant with $U(P)$
is a nonzero constant multiple of $D$.
Its expression $e(U)(P)Y-q(P)(X-\beta(P)Y)$ gives
\[
 \deg_T D=mb+U_p,\qquad U_p+t=\deg_TD+(t-mb).
\]
Indeed $e(U)(P)Y$ has negative degree. Both summands in the second
identity are nonnegative integers. The two decompositions of $1$
give precisely
\begin{align*}
 t=mb   &\quad v=u U(P)+(aT+w)V(P),\\
 t=mb+1 &\quad v=(aT+w)U(P)+u V(P),
         \qquad u,a\in\C^\times,\quad w\in\C .
\end{align*}
In the first case $\deg_T(Dq'(P))<mb$, and in the second it is
less than $mb+1$. Comparison in $Y=Aq(P)+Dq'(P)$ gives the stated
degrees of $A$. Conversely the inverse basis has entries in $R$
after substitution, so the linear coefficient excludes an old pair
and the constant unit ensures primitivity. The $V$-term strictly
dominates in the residual, using $1-mr<-mb$ in the second case.

For completeness take $p$ minimizing $U_i$. The degree of the
difference of the residuals gives
$U_i=\max(U_p,t+m\Delta_{ip})$, since a drop would violate minimality.
Set $t_0=mb$ if $t=mb$ and $t_0=mb+1$ otherwise.
The identity for $\deg_T D$ gives $U_p\ge1-t_0$ (when $t=mb$, use $U_p+t\ge1$). Hence
\[
 \deg_T F_P(v)=\sum_i U_i\ \ge\
 \Phi_p(t_0),\qquad
 \Phi_p(x)=\sum_i\max(1-x,x+m\Delta_{ip}).
\]
Equality requires $U_p=1-t_0$ by the $p$th term and $t=t_0$
by any positive difference. Conversely each displayed family
realizes its score since $1-2t$ is congruent to $1$ or $-1$
modulo $m$. In particular
\[
 N_F(P)=\min_{p,\ b\ {\rm normal\ for}\ p,\ \epsilon=0,1}
              \Phi_p(mb+\epsilon).
\]
Indeed every score is attained and every admissible value dominates
a score. The nearest set is $I_p(t)=\{i:2t+m\Delta_{ip}<1\}$.
At a winning score, repeating the necessity argument with each
member of this set shows that the corresponding families coincide.
Conversely a minimizer with the same $t$ and nearest set belongs to
the displayed family for $p$. Thus the distinct families are indexed
by $(t,I_p(t))$.

\section{Which final jump can matter?}
For a fixed $p$, put $c=c_p$ and
\[
 h(x)=-dx+\sum_{i\ne p}\pos{2x+\Delta_{ip}} .
\]
Direct evaluation gives
\begin{align*}
 \Phi_p(mx)   &=m h(x)+1+\#\{i\ne p:2x+\Delta_{ip}\le0\},\\
 \Phi_p(mx+1) &=m h(x)+\#\{i\ne p:2x+\Delta_{ip}\ge0\}
\end{align*}
for integral $x\ge0$. Both counts include equality. List all normal
degrees $x$ with $2x\le c$ using depth $\pos{c-1}$. Let $b$ be
the last one and $r$ its successor. For $x\ge r$ the slope of $h$
is $d-2>0$, the intercepts are $1,d-1$, and the only remaining
possible winner is $mr$.

Put $k=\#\{i\ne p:2b+\Delta_{ip}<0\}$ and $A=d-2-k\ge0$ using
a positive difference. Then
\begin{align*}
 h(r)-h(b)&=(d-2)(r-b)-\sum_{i\ne p}\pos{-2b-\Delta_{ip}}\\
           &\ge (d-2)(r+b-c)+A(c-2b),\\
 \Phi_p(mr)-\Phi_p(mb+1)&=m\bigl(h(r)-h(b)\bigr)-A .
\end{align*}
If $r+b>c$ this difference is strictly positive because
$m(d-2)>A$. If $r+b=c$ then $c>2b$, so the difference is
nonnegative. In this boundary case it vanishes precisely when
$k=d-2$ and all $k$ strictly negative terms $2b+\Delta_{ip}$
have $\Delta_{ip}=-c$. A tie here still needs a global comparison.

\begin{proof}[Proof of sufficiency in Theorem~\ref{depth}]
To get the value, detect only a successor with $r+b<c$.
For all labels detect $r+b\le c$. If $2b=c$ both tests are
unnecessary. Otherwise the monic $q$ at $b$ uses depth $2b\le c-1$.
The first nonzero negative coefficient of $\beta q$ is at $-r$.
Its coefficient at $-s$ can be read through depth $s+b$ of $\beta$.
Test $b<s\le c-1-b$ for the first task or $b<s\le c-b$ for the
second. If all tests vanish the corresponding successor can
be ignored. This also covers empty ranges and $b=0$.
The nearest sets use only the differences and the labels.
If $\Delta$ is supplied and $C_0\le1$, the value needs only the
scores at $b=0$ because $r+b<c$ is impossible. If $C_0=0$ the
same holds for labels since $r+b\le c$ is also impossible.

To reconstruct actual families all normal $x$ with $2x\le c$
use depth $2x$. A remaining winner at $r$ satisfies $r+b\le c$
and has the first displayed shape, with $t=mr$.
Changing $U$ at $r$ by a constant multiple of $V$ merely
reparametrizes $w$. Lemma~\ref{normal} therefore requires only
$2r-1\le 2c-1$. For $c=0$ polynomial parts suffice.
\end{proof}

\section{A matching criterion and a shorter value test}
Now $d=2r\ge4$. The following identity is related to the pairing
property of trees (see \cite[Section~4.1]{BC}). We give a direct
proof for signed weights. For a real symmetric off-diagonal array $D$ put
\[
 W(D)=\max_{\mathcal M}\sum_{\{i,j\}\in\mathcal M}D_{ij},
 \qquad
 R_p(D)=\text{sum of the $r$ largest off-diagonal entries in row $p$},
\]
where the maximum runs over perfect matchings. If
$D_{ij}\le\max(D_{ip},D_{jp})$ for distinct indices, then
\begin{equation}\label{match}
                       W(D)=\min_p R_p(D).
\end{equation}
Indeed any matching is bounded by $R_p(D)$, assigning to each
edge the endpoint farther from $p$, with $D_{pp}=-\infty$.
Starting with all vertices, split a set of size greater than $r$
at its largest internal weight $h$ into the classes $D_{ij}<h$.
Continue inside a class larger than $r$ if one exists. At the last
split every class has size at most $r$, and the $k<r$ vertices
outside the last set have weights strictly above $h$ to it, constant
on that set for each outside vertex. For $p$ in the last set
the class containing $p$ has size at most $r$, leaving at least
$r-k$ internal vertices in other classes. Its top $r$ row entries
thus consist of the $k$ outside weights and $r-k$ copies of $h$.
Arrange the classes and the outside group consecutively around a
circle of $2r$ positions. Pair opposite positions. No group has more
than $r$ positions, so the $k$ outside vertices meet internal ones
and all other pairs have weight $h$. The sum is $R_p(D)$.

\begin{proposition}\label{criterion}
Always $N_F(P)\ge r+mW(\Delta)$. Equality holds exactly when there
is an attainable half. In that case every minimizer has such a half.
\end{proposition}
\begin{proof}
For each edge the smaller residual degree is at least $1-t$.
The larger is at least $t+m\Delta_{ij}$ by subtraction. Summing
over a matching proves the bound. At equality in a maximizing
matching both estimates are sharp on each edge. Its smaller value
is $1-t$ and its larger value is strictly greater, since at any
branch with local equality $t=mb$ or $mb+1$ and $2t-1$ is not
divisible by $m$. This gives the required half.

Conversely let $A$ be an attainable half and $p\in A$. For its
witness each outside index $j$ has $U_j=t+m\Delta_{ij}$ for every
$i\in A$ by subtraction. Pair $A$ bijectively with its complement.
The witness attains the bound of this matching and hence the maximum
bound. In particular
\[
             W(\Delta)=R_p(\Delta)=\sum_{j\notin A}\Delta_{pj}
\]
since the outside differences strictly exceed the inside ones.
Finally any minimizing family with $r$ nearest roots has local equality
by the general score argument, proving the claimed equivalence.
\end{proof}

\begin{proof}[Upper bounds in Theorem~\ref{half}]
For the value assume the promise. With the full matrix the value
follows immediately. Otherwise let $c=C_0\ge2$ and read through $c-2$.
Keep every visible
difference degree and assign $1-c$ to every still indistinguishable
pair. Write $D$ for this array. Then $D\ge\Delta$. For $p$ in an
attainable half $A$ the $r$ outside entries in row $p$ are at least
$1-c$ since they strictly exceed the inside degrees, all at least
$-c$. They remain unchanged and no other entry can exceed the least
of them after the replacement. Thus
\[
       W(\Delta)=\min_i R_i(\Delta)\le\min_iR_i(D)
                   \le R_p(D)=W(\Delta).
\]
This determines the value without testing a normal degree. For
$c\le1$ depth zero already gives the matrix.

For the remaining outputs read through $\pos{c-1}$, with $c=C_0$,
so $\Delta$ is known. At a normal $b$, write $t=mb+\epsilon$,
$\epsilon\in\{0,1\}$. The nearest set is
$\{i:2b+\epsilon+\Delta_{ip}\le0\}$. Size $r\ge2$ requires
$2b+\epsilon\le c$. Enumerating exactly these normal levels and
testing the size therefore detects existence, and when there is a
half it finds all winners by Proposition~\ref{criterion}.
If $\Delta$ is given, the determinants cost at most
$\pos{2\lfloor c/2\rfloor-1}$. When $c\le1$ only $b=0$ can
occur, so neither detection nor labels need any root coefficients.
For the pairs, $\epsilon=0$ uses $U$ modulo $\C V$ and $V$ at cost
$\pos{2b-1}$. If $\epsilon=1$, then $c\ge1$ and the full columns
cost $2b\le c-1$. This proves all sufficiency assertions.
\end{proof}

\section{Sharpness constructions}
\begin{lemma}\label{lift}
For integers $L,M\ge0$ prescribe $d-1$ distinct Laurent polynomials
$p_i$ with exponents in $[-L,M]$. Put $D=(d-1)L+dM+3$ and homogenize
\[
              f(z)=z^d-S^D\prod_{i=1}^{d-1}(z-p_i)+S .
\]
This gives an admissible form with $d-1$ roots
$\beta_i=p_i+O(S^{-L-2})$ and a last root
$\beta_d=S^D-\sum_{i<d}\beta_i$.
\end{lemma}
\begin{proof}
All product coefficients after scaling are divisible by $S^3$,
so Eisenstein at $S$ applies. At $z=p_i+uS^{-L-1}$ the scaled
product has highest degree $D-L-1+\sum_{j\ne i}\de(p_i-p_j)\ge dM+2$
with initial coefficient a nonzero multiple of $u$. This dominates
both $z^d$ and $S$. After division by that power of $S$, the simple
root $u=0$ lifts recursively in $S^{-1}$,
giving the required error. The trace supplies the remaining root.
\end{proof}
For fixed $d,L,M$, agreement of the prescriptions through depth
$\ell\le L$ gives agreement of the last roots through that depth
by the trace. Unless otherwise stated take $M=0$. All specific
examples below have integral polynomial coefficients before the
fixed substitution $P$.

At an integer level $\ell=2b+\epsilon$ the group of $p$ is
$\{i:\Delta_{ip}\le-\ell\}$. For $\ell>0$ its members share
the prefix of $p$ through depth $\ell-1$, and the coefficients
at depth $\ell$ are allowed to differ. We call this level
\emph{available} for $p$ if some admissible pair of denominator
degree $t=mb+\epsilon$ attains $U_p=1-t$. By Section~3 this holds
exactly when $M_b$ is nonsingular. Merely realizing the same nearest
set with a larger residual degree does not imply availability.

For a geometric half that is not attainable, take $d=4$, $L=2$,
$x=S^{-1}$ and prescriptions $x^2,2x^2,x$. The first two roots
form a half only at level $2b+\epsilon=2$, where their $M_1$ vanishes.
At levels zero and one the three small roots stay together, and at
higher levels than two all roots are isolated.

\subsection*{Unrestricted case in each degree}
Let $c=C_0\ge1$, $L=2c-1$ and $x=S^{-1}$. Use Lemma~\ref{lift}
with $p_i=a_i x^c$, $a_i=i$ for $1\le i<d$.
The small roots have mutual differences of degree $-c$ and all
differences to the large root have degree $D$. These degrees are
the same in every modification below. A nearest large root gives
a score at least $1-t+(d-1)(t+mD)>mD+1$.

The pair $(1,T)$ gives $mD+1$, so a minimizer must have a nearest
small root. The large residual then has degree $t+mD$. Indeed the large
root never ties for nearest at a minimum, by its strict score
bound, so subtraction gives the assertion.
For $t<mc$ the small residuals all have degree $\deg_T X\ge0$,
strictly positive if $t=0$ by newness. Thus the least value here
is $mD+1$, attained only at $t=1$ with $X$ constant, giving one
family. For $t\ge mc$ the score is at least
\[
          1-t+(d-2)(t-mc)+t+mD=mD+1+(d-2)(t-mc).
\]
At $t=mc$ every small root attains equality as a singleton.
To see this,
take $X=1$ and $Y=[\beta_i^{-1}]_+(P)+T$. The $i$th residual
has degree $1-mc$ and every other small residual has degree zero.
Thus there are $d$ families. The same lower estimates apply if one
$a_i$ vanishes or terms of order greater than $c$ in $x$ are added
while preserving the differences. Each comparison starts afresh
from the reference list.

\paragraph{Value.}
For $c\ge2$ add $x^{c-1}$ to every small prescription. The input
is unchanged through $c-2$. Take the same reciprocal choice for
one of the new small roots, now at $t=m(c-1)$. The residual there
has degree $1-t$, and all other small residuals have degree
$\max(1-t,t-mc)<0$ since $1-2t$ is not divisible by $m$.
Thus the value is strictly below $mD+1$. For every $C_0\ge2$
the full difference matrix alone therefore fails to determine the
value on the unrestricted input class, even with $C=C_0$.

\paragraph{Labels and count.}
Replace $a_1$ by zero. Even through $c-1$ the data agree.
At $t=mc$ the first residual has degree $\deg_T X\ge0$, ruling
out this singleton. All other singletons survive. There are now
$d-1$ families with the same minimum. This also proves the lower
bound for the actual sets at $c=1$, for instance the original
pair $(1,P+T)$ no longer minimizes.

\paragraph{Actual pairs.}
For $c\ge2$ add $x^{2c-1}$ to all prescriptions. The prefixes
agree through $2c-2$. The pair $(1,P^c+T)$ minimizes in the original
example. At the first root its residual degree increases from
$1-mc$ to $m(1-c)$. All other residual degrees are unchanged.
The same minimum $mD+1$ is still attained at $t=1$.
This proves the sharpness in Theorem~\ref{depth}.

\subsection*{With an attainable half}
Let $d=2r\ge4$, $c=C_0\ge2$, $b=\lfloor c/2\rfloor$.
Again $x=S^{-1}$. In the examples from Lemma~\ref{lift} take $L=c$
and start with $r$ prescriptions
\[
                    p_i=Q+i x^c,\qquad 1\le i\le r,
\]
and call their indices $A$. Here $Q\in x\mathbb Z[x]$ has degree
at most $c-1$, with zero allowed. The other $r-1$ prescriptions
are distinct nonzero integer constants unless specified otherwise.
With these constant outsiders, the nearest set at any available
level $1\le 2b'+\epsilon\le c$ on $A$ is $A$, in particular at
level $1$ with $b'=0$. At level zero it contains all $2r-1$ small
roots. A different half is impossible because the large root is
isolated, so two halves must intersect, and intersecting ultrametric
balls are nested.

\paragraph{Value with only a contact bound.}
For $c\ge3$ put $Q=x^b$. Replace one of the outside constants
by $x^b+x^j$, for $j=c-2$ or $j=c-1$. In this comparison the half
is attainable at level $c$ since $M_b$ on $A$ is the reverse
identity. Its inside differences have degree $-c$ and the new
outside difference has degree $-j$. The prefixes agree through
$c-3$ while Proposition~\ref{criterion} gives
\[
                         N_F(P)=r+m(D-j).
\]
Thus the value depth is sharp even if the true contact bound is known.

\paragraph{Labels and counts with known differences.}
Return to the constant outside prescriptions. For $\lambda=0,1$
put
\[
 Q=
 \begin{cases}
   \lambda x,& b=1,\\
   x^{b-1}+\lambda x^{2b-1},&b>1 .
 \end{cases}
\]
The inputs agree through $2b-2$ and have the same $\Delta$.
On $A$ only the last normality test through $b$ changes. The top left block
of size $b-1$ of $M_b$ is the reverse identity and its last row
and column are zero away from the corner $\lambda$. Thus the
level $2b$, and also $2b+1$ when $c$ is odd, is available only
for $\lambda=1$. This changes the count. It also changes the sets
of pairs, since $t=mb$ occurs only then.

\paragraph{Odd bound without the difference matrix, even with exact contact.}
Let $c=2b+1$. We now use two groups of $r$ roots, so that contact
$c$ persists even when the last level of one group is lost. Put
$D=r+2c+3$, $E=r(D-c+1)-D>0$, $g=z(z-S^D)+S^{D-b}$ and
\[
 f_\lambda=g^r-S^{r(D-c)}-\lambda S^E z+S,\qquad \lambda=0,1.
\]
Both polynomials are Eisenstein at $S$. The two groups have expansions
\begin{align*}
 A_1:\quad & S^{-b}+uS^{-c}+O(S^{-c-1}),&&(-u)^r=1,\\
 A_2:\quad & S^D-S^{-b}+wS^{-k}+O(S^{-k-1}),&&w^r=1,\qquad k=c-\lambda .
\end{align*}
Indeed, substituting the first two terms of $A_1$ and dividing by
$S^{r(D-c)}$ gives initial polynomial $(-u)^r-1$ since $D>r$.
In $A_2$, division by $S^{r(D-k)}$ gives $w^r-1$. The term $-1$
comes from $-S^{r(D-c)}$ for $\lambda=0$ and from $-S^Ez$ for
$\lambda=1$. All initial roots are simple. These lifts exhaust the
$2r$ roots.

The groups have cross degree $D$, internal degrees $-c,-k$ and
prefixes independent of $\lambda$ through $c-2$. Each group is a
nearest half at level zero, and $C=c$ in both inputs. The matrices
$M_b$ on the groups are respectively the reverse identity and its
negative. All earlier winning levels agree. At level $c$ the
$A_2$ family is present only for $\lambda=0$, while $A_1$ still wins
for both. In particular a family disappears even though the set
of winning denominator degrees is unchanged.

\paragraph{Odd bound and actual pairs with known differences.}
Return to Lemma~\ref{lift} with $L=c=2b+1$, $M=0$, the group $A$
and constant outsiders. Use
$Q=x^b+\lambda x^{2b}$ with $\lambda=0,1$.
The prefixes agree through $c-2$ and all normality tests up to $b$
coincide. The primitive new pair
\[
                 (X,Y)=(T,TP^b+1),\qquad t=mb+1,
\]
has degree of residual $-mb$ on $A$ for $\lambda=0$.
For $\lambda=1$ the extra term has degree $1-mb$ and dominates there.
The remaining residual degrees stay fixed. Thus this pair attains
the common minimum for $\lambda=0$ only. This proves all the
positive-depth assertions of the second table.

\subsection*{Detecting the promise}
Let $c=C_0\ge2$ and $b=\lfloor c/2\rfloor$. For the known-matrix
lower bound take the prescriptions of the
corner-entry example in the paragraph on labels and counts.
Replace one constant outsider by $Q+x^{c-1}$. The full matrix
$\Delta$ is unchanged between $\lambda=0,1$, and all prefixes
agree through $2b-2$. At levels $1,\dots,c-1$ the group containing
$A$ has size $r+1$. At level zero it has size $2r-1$.
The other groups at positive levels outside it are singletons.
The sole possible half is $A$ at level $c$, available exactly
for $\lambda=1$. This proves sharpness also without the matrix
when $c$ is even.

For odd $c=2b+1\ge3$ without the matrix, keep the exact contact
$C=c$ in both examples. In Lemma~\ref{lift} take $L=c$, $M=0$ and
use the following $r+1$ small prescriptions, completed by $r-2$
distinct nonzero integer constants.
\[
 p_i=x^b+i x^c\quad(1\le i\le r),\qquad
 p_{r+1}=x^b+(r+1)x^j,\qquad j=c-1\ \text{or}\ c.
\]
The first $r$ roots realize contact $c$ in either input.
All indexed prefixes, including the last root by the trace,
agree through $c-2$. At level zero the small group has size
$2r-1$. At levels $1,\ldots,c-1$ the displayed group has size
$r+1$ and every other group is a singleton. At level $c$ it
splits into $r$ and $1$ if $j=c-1$, but remains of size $r+1$
if $j=c$. In the first case $M_b$ for the first $r$ roots is
the reverse identity, so the half is attainable. In the second
case no half occurs, since all groups are singletons above $c$.
This proves the lower bound $c-1$ for every $r\ge2$.

In particular, for $d=4$ and $c=3$ the two lists are
$(x+x^3,x+2x^3,x+3x^2)$ and $(x+x^3,x+2x^3,x+3x^3)$.
Exact maximum contact requires a pair to agree through $c-1$,
but allows three roots to agree that far. They can have three
distinct coefficients at $x^c$ and hence separate only at level
$c+1$.

\subsection*{Depth zero versus no coefficients}
In Lemma~\ref{lift} put $L=0$, $M=1$ or $2$, and take all $d-1$
prescriptions equal to distinct positive integer multiples of $S$.
Then $C=0$, and the small roots win individually at $t=0$ with
value $1+m((d-2)+D)$. This varies with $D$. With distinct constant
prescriptions instead, all small roots occur together at $t=0$
with score $d-1+mD$, tied with the individual scores at $t=1$.
These comparisons follow from the two scores at $b=0$, the large
root having strictly larger scores.

For $d=2r$ take $r$ distinct constant prescriptions and $r-1$
distinct positive integer multiples of $S$. The constant group
alone wins at $t=0$, with value $r+m(r-1+D)$, by the half criterion.
It is the only possible half. Varying $D$ changes the value,
and permuting the labels can change the winning labels in the joint
output while preserving the family count. These give the two
depth-zero lower bounds under the promise without a supplied matrix.
The all-linear example admits no half, proving the detection
claim at depth zero as well. For the exact-contact decision at
$C=1$ use $L=1$, $M=0$. The list $i x$ for $1\le i<d$ has no
half. Keeping the first $r$ of these prescriptions and replacing
the other $r-1$ by distinct nonzero constants gives a half at
level one. Both lists have contact one.

Finally the change $F(X,Y)\mapsto F(X-S^NY,Y)$ preserves every
difference and transports minimizers by $(X,Y)\mapsto(X+P^NY,Y)$.
For any fixed original minimizer, the value at that same ordered
pair for the changed form tends to infinity in degree with $N$,
since $Y\ne0$. Thus no matrix alone suffices for the pair output.

\paragraph{Relation to earlier work.}
The general upper bounds and column arguments come from the
working note \emph{Three sharp Laurent precision bounds for
primitive minima} (M07). The cross-pair argument, the shorter
half-size tests and parity examples, and the lifting lemma
originate in working notes M11, M12 (Section~5) and M16,
respectively. We give the proofs here, together with the
two-group construction and separate sharpness examples for
detecting an attainable half.

\section*{AI-use disclosure}
This manuscript was primarily generated with the assistance of AI. Independent human verification is not claimed.

\end{document}